\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{longtable,booktabs,array,calc}

\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={The Shortest Cancellation-Proof Schedules: Exact Pair Covering Numbers for Infinite Families},pdfauthor={Thomas James Ball}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{The Shortest Cancellation-Proof Schedules: Exact Pair Covering Numbers for Infinite Families}
\author{Thomas James Ball}
\date{11 December 2026}

\begin{document}
\maketitle

\begin{abstract}
How few sessions of fixed size suffice if every pair of participants must still meet after any $\lambda-1$ sessions are cancelled? We bound the number of sessions by a trace of the normalized excess of pair meetings and obtain an explicit lower bound depending only on population, session size and multiplicity. For each prime power $q\ge3$, the bound proves optimality of scaled affine-hyperplane coverings on an interval of populations below the full affine construction. At block size $Kt$, a single value of the minimum holds throughout the $(q-1)t+1$ consecutive populations ending at $qKt$. For example, 155 sessions of 200 are necessary and sufficient for 996 people when each pair must meet six times. The applicable direct bounds of Horsley and Horsley–Singh give 154 there. Schönheim’s bound already gives 155 for the four larger populations through 1,000.
\end{abstract}

\section{Indexed pair coverings}\label{indexed-pair-coverings}

A schedule on \(v\) people is a list of \(b\) blocks, each a
\(k\)-element subset. Distinct indices may have the same block. A
schedule survives the cancellation of any \(\lambda-1\) or fewer blocks
precisely when every pair of distinct people occurs together at least
\(\lambda\) times. Write \(C_\lambda(v,k,2)\) for the least such \(b\).
This convention counts each indexed occurrence.

\textbf{Theorem 1 (normalized excess).} Suppose \(2\le k<v\) and
\(\lambda\ge1\) are integers. Let \(d_i\) be the number of blocks
containing person \(i\). Every indexed \(\lambda\)-fold pair covering
satisfies

\begin{equation}
 b\ \ge\ \sum_{i=1}^{v}\frac{d_i-\lambda}{kd_i-\lambda v}.
\tag{1}
\end{equation}

Put \(R=\lceil\lambda(v-1)/(k-1)\rceil\), \(n=R-\lambda\),
\(H=kR-\lambda v\), \(\alpha=n/H\) and \(\beta=(n+1)/(H+k)\). Then

\begin{equation}
 C_\lambda(v,k,2)\ \ge\
 \left\lceil\frac{v\{\alpha+R(\alpha-\beta)\}}{1+k(\alpha-\beta)}\right\rceil.
\tag{2}
\end{equation}

The first inequality retains individual attendance counts. The second
uses only their integrality and their sum. Section 3 shows how its
ceiling stays at the size of an affine construction as the population
decreases.

\section{Proof of the lower bound}\label{proof-of-the-lower-bound}

Let \(A\) be the \(v\) by \(b\) incidence matrix, with people indexing
rows. Put \(E=AA^{\mathsf T}-\lambda J\), where \(J\) is the all-ones
matrix. For \(i\ne j\), \(E_{ij}\) counts meetings beyond the required
\(\lambda\). Counting the other attendees in the blocks through \(i\)
gives \(d_i(k-1)\ge\lambda(v-1)\), so \(d_i\ge R>\lambda\). Thus every
entry of \(E\) is nonnegative. Its diagonal is \(d_i-\lambda\), and row
\(i\) sums to \(s_i=kd_i-\lambda v>0\).

Let \(D=\operatorname{diag}(s_i)\) and \(T=D^{-1/2}ED^{-1/2}\). Symmetry
and the row sums give, for every real vector \(z\), \[
 z^{\mathsf T}(D-E)z=\tfrac12\sum_{i,j} E_{ij}(z_i-z_j)^2\ge0.
\] Consequently \(x^{\mathsf T}Tx\le\|x\|^2\). On the orthogonal
complement of the column space of \(D^{-1/2}A\) we also have \[
 x^{\mathsf T}Tx=-\lambda\bigl(\mathbf1^{\mathsf T}D^{-1/2}x\bigr)^2\le0.
\] Take an orthonormal basis adapted to that column space. Each basis
vector in the space contributes at most one to the trace, and each
vector in its complement contributes at most zero. Its dimension is at
most \(b\). In the point basis the trace is exactly the sum in (1),
proving the claim even when \(T\) has negative eigenvalues.

To remove the unknown \(d_i\), set \(e=d_i-R\) and
\(f(e)=(n+e)/(H+ke)\). We have \(H=n+R(k-1)-\lambda(v-1)>0\) and
\(kn-H=\lambda(v-k)>0\). In particular \(\alpha=f(0)>\beta=f(1)\). The
line through the values at zero and one gives an integer lower bound at
every \(e\ge0\), by the identity \[
 f(e)-\{\alpha-(\alpha-\beta)e\}
 =\frac{k(kn-H)e(e-1)}{H(H+k)(H+ke)}.
\] Indeed \(e(e-1)\ge0\) for every nonnegative integer \(e\). Summing
this identity as an inequality, applying (1) and counting the \(bk\)
occupied seats gives \[
 b\ \ge\ v\alpha-(\alpha-\beta)(bk-vR).
\] The coefficient \(1+k(\alpha-\beta)\) is positive. Dividing and
rounding upward proves (2). \(\square\)

\section{An exact interval at every prime-power
order}\label{an-exact-interval-at-every-prime-power-order}

\textbf{Theorem 2.} Let \(q\ge3\) be a prime power and \(m\ge2\). Put \[
 h=q^{m-1},\qquad \lambda=\frac{h-1}{q-1},\qquad B=q(q\lambda+1).
\] For positive integers \(u,t\), write \(K=uh\) and \(V=qK-q+1\). If

\begin{equation}
 Q=K^2-(B-1)K-(h-1)(B-2)>0,
\tag{3}
\end{equation}

then for every integer \(v\) with \(Vt\le v\le qKt\), \[
 C_\lambda(v,Kt,2)=B.
\] The upper bound has distinct block supports. The lower bound permits
repeated supports. The condition \(u\ge q+3\) suffices for (3).

\textbf{Lower bound.} Apply (2) at \(v=Vt\) and block size \(Kt\). With
\(r=q\lambda\) the difference \(r(Kt-1)-\lambda(Vt-1)\) equals
\((h-1)(t-1)\), which is nonnegative and strictly less than \(Kt-1\).
Thus \(R=r\). Since \(r-\lambda=h-1\), substitution gives \(\alpha=1/t\)
and \(\beta=h/[(K+h-1)t]\). The expression before the ceiling in (2)
simplifies to \[
 F=\frac{V\{(r+1)K-\lambda\}}{K^2+h-1},\qquad
 F-(B-1)=\frac{Q}{K^2+h-1}.
\] Condition (3) therefore forces at least \(B\) blocks. The covering
number at fixed block size and multiplicity is nondecreasing in the
population: restrict the blocks to any smaller population of at least
the block size, then refill each short block. Every retained pair keeps
its meetings. The lower bound follows throughout the interval, including
populations between consecutive multiples of \(t\).

For the sufficient condition, \(B=q(qh-1)/(q-1)<q^2h/(q-1)\). Hence
\(Q>h^2\{u^2-q^2(u+1)/(q-1)\}\). The ratio \(u^2/(u+1)\) increases for
\(u>0\), and at \(u=q+3\) the needed numerator is \[
 (q-1)(q+3)^2-q^2(q+4)=q^2+3q-9>0.
\] This proves the advertised sufficient range. The argument makes no
assertion about the smallest possible \(u\).

\section{The affine construction and distinct
refill}\label{the-affine-construction-and-distinct-refill}

In \(\mathbb F_q^m\), take every affine hyperplane. Nonzero linear forms
modulo nonzero scalars give \((q^m-1)/(q-1)=q\lambda+1\) directions.
Choose one form per direction and take its \(q\) level sets. Each has
\(h\) points, each point is in one block of every direction, and the
number of blocks is \(B\). The difference of two distinct points is
nonzero. Its annihilator in the dual space has dimension \(m-1\), giving
exactly \((q^{m-1}-1)/(q-1)=\lambda\) directions in which the pair
shares a block.

These blocks have distinct supports. Translating a nonempty level set by
the negative of any of its elements recovers the kernel. Two nonzero
forms with the same kernel are proportional, as one sees by fixing a
vector where one form takes value one and decomposing every vector along
it and the kernel. Within a chosen direction, different values give
disjoint level sets.

Replace each original point by \(ut\) copies. There are \(qKt\) people
and \(Kt\) in each block. Copies of distinct points retain their
\(\lambda\) meetings, while copies of the same point meet \(q\lambda+1\)
times. Distinct supports remain distinct. This is the classical affine
scaling construction. Horsley--Singh, Lemma 8, explicitly clone and
restrict affine hyperplanes for ordinary coverings of strength \(m\).
Their construction supplies the upper bound here by counting meetings of
pairs in the same geometry {[}3{]}.

\textbf{Distinct refill.} Suppose the current blocks are distinct of
size \(k'\) and deleting one person leaves \(N\) people. Reserve all
unaffected blocks. Each shortened block has \(k'-1\) people and
\(N-k'+1\) possible fillers. Any already reserved full block forbids at
most one filler for this particular shortened block. If \(N-k'+1\ge B\),
the at most \(B-1\) other reserved supports leave a choice. Fill one
short block at a time and reserve its new support. Surviving pairs
retain all their meetings.

Under (3), \(K>B-1\). Also \(V=q(K-1)+1\ge2K\), since \(q,K\ge3\). Hence
even the final step has \(N-Kt+1\ge Kt+1\ge B\). Starting from \(qKt\)
and deleting one person at a time yields a distinct witness at every
population in Theorem 2. \(\square\)

At the untrimmed endpoint \(v=qk\), \(k=uth\), Schönheim already gives
\(B\). Indeed the replication ratio is \(q\lambda+(h-1)/(k-1)\) with the
last term in \((0,1]\). The replication ceiling is \(q\lambda+1\) and
the outer ceiling is \(B\) {[}1{]}. Horsley's Lemma 16 and Theorem 17
give a precedent for exact trimmed intervals from affine planes at
multiplicity one {[}2, §7{]}.

\section{Where the stronger lower bound
matters}\label{where-the-stronger-lower-bound-matters}

Take \(q=5\), \(m=3\), \(u=8\), \(t=1\). Then \(h=25\), \(\lambda=6\),
\(K=200\), \(B=155\) and \(V=996\). The difference in (3) is
\(40{,}000-154\cdot200-24\cdot153=5{,}528\). Thus 155 blocks suffice
throughout \(996\le v\le1000\). At \(v=996\) the required replication
ceiling falls to \(R=30\) because \(6\cdot995=30\cdot199\).

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Direct bound at \((996,200,6)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Before final ceiling
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Blocks required
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Schönheim, Theorem I {[}1{]} & \(747/5\) & 150 \\
Horsley 1, 14(c); Horsley--Singh 6, 18(c) & \(10{,}292/67\) & 154 \\
Horsley 14(a); Horsley--Singh 18(a) & \(144{,}669/940\) & 154 \\
Theorem 1, equation (2) & \(771{,}153/5{,}003\) & \textbf{155} \\
\end{longtable}
}

For the published pair bounds, write \(d=R(k-1)-\lambda(v-1)=0\) and
\(n=R-\lambda=24\). Their common expression is
\(v[a+R(a-b)]/[1+k(a-b)]\). The basic bound and part (c) use
\((a,b)=(1,0)\); part (a) uses \((1,13/200)\). Part (c)'s radical gives
\(b=0\) at \(d=0\). Part (b) needs \(d\ge n/2\), and Horsley 11 and
Horsley--Singh 15 need \(d\ge n\). For {[}3{]} at strength two the
subset order is one. The auxiliary strength-one minimum is exactly 30:
partition 995 points into five groups of 199 and repeat the partition
six times, attaining the seat count. This gives \(a_1=24\) and \(d=0\)
in their notation {[}2, §§1, 5--6; 3, §§2--3, 5--6{]}. Our fraction
exceeds 154 by \(691/5{,}003\).

\textbf{At 997--1,000, Schönheim already settles exactness.} For each of
those four populations the inner ceiling is 31 and
\(\lceil31v/200\rceil=155\). The distinction at 996 concerns the lower
bound. The affine upper construction is available at all five
populations.

\textbf{Corollary (ordinary triples at 996).} The minimum number of
200-person blocks covering every triple among 996 people is 155. Indeed,
fix a pair: 994 possible third people must be covered, with at most 198
in each block through that pair. It therefore meets at least
\(\lceil994/198\rceil=6\) times. The pair lower bound gives 155. For the
reverse inequality apply Horsley--Singh, Lemma 8, with strength three,
\(q=5\) and replication factor eight. Equivalently, any three affine
points in dimension three lie in a plane; cloning and restriction
preserve coverage. Theorem 10 of {[}3{]} assumes a factor of at least
\(2q+2=12\). The corollary uses Lemma 8 for its upper bound.

\section{Formal verification and
scope}\label{formal-verification-and-scope}

The published preprint and its accompanying formal proof archive are
available through Zenodo at
\href{https://doi.org/10.5281/zenodo.25075538}{doi:10.5281/zenodo.25075538}.

The accompanying Lean sources use one indexed-cover definition for the
arithmetic lower bound and the distinct geometric witnesses. The
following are the declaration names after the common prefix
\textbf{Cancellation.Incidence.}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Declaration after the prefix
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Mathematical content
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{NormalizedExcess.indexed\_trace} & The individual-degree trace
bound (1) \\
\texttt{GeneralSecant.ceiling\_bound} & The integer-secant consequence
(2) \\
\texttt{Deletion.iterate\_refill\_distinct} & Iterated restriction with
distinct refill \\
\texttt{AffineOrder.minimum\_of\_seed} & Exact interval under the
quadratic test, given a distinct seed \\
\texttt{FiniteAffine.field\_seed} & Finite-field affine seed with exact
pair counts and distinct supports \\
\texttt{FiniteAffine.prime\_power\_minimum} & Theorem 2 under (3), for
prime powers \\
\texttt{FiniteAffine.prime\_power\_of\_clone\_count} & Theorem 2 under
the sufficient condition \(u\ge q+3\) \\
\end{longtable}
}

The proof companion pins Lean 4.33.1 and a specific Mathlib commit. It
contains source, a clean-build script, an axiom audit and kernel-replay
receipts. The accompanying README gives the archive hash and the offline
replay command. Theorem 2 specializes to the 996-person pair result. The
numerical comparisons in §5 have a separate exact rational checker. The
triple corollary is a deduction in this paper from the pair theorem and
the published upper construction.

The comparison in §5 concerns the displayed direct published bounds at
those inputs. It leaves historical priority open. We have not verified
all corollaries of Bryant et al.~{[}4{]} or the coverage of
arbitrary-multiplicity tables.

\textbf{Author contribution and AI use.} Thomas James Ball directed the
investigation, proposed testing whether shorter schedules could be ruled
out, and called for general bounds across related instances. Under his
direction, OpenAI's ChatGPT and Codex developed the mathematical
arguments, wrote the Lean formalization and computational checks,
compared sources, and drafted the manuscript.

\section*{References}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  J. Schönheim, ``On coverings,'' \emph{Pacific Journal of Mathematics}
  \textbf{14} (1964), 1405--1411.
  \href{https://msp.org/pjm/1964/14-4/pjm-v14-n4-p29-p.pdf\#page=4}{Theorem
  I, p.~1407}.
\item
  D. Horsley, ``Generalising Fisher's inequality to coverings and
  packings,'' \emph{Combinatorica} \textbf{37} (2017), 673--696.
  \href{https://arxiv.org/html/1409.0485}{Author text, §§1, 5--7}.
\item
  D. Horsley and R. Singh, ``New lower bounds for t-coverings,''
  \emph{Journal of Combinatorial Designs} \textbf{26} (2018), 369--386.
  \href{https://arxiv.org/html/1706.06825\#S4}{Author text, especially
  §4, Lemma 8}.
\item
  D. Bryant, M. Buchanan, D. Horsley, B. Maenhaut and V. Scharaschkin,
  ``On the non-existence of pair covering designs with at least as many
  points as blocks,'' \emph{Combinatorica} \textbf{31} (2011), 507--528.
  \href{https://research.monash.edu/en/publications/on-the-non-existence-of-pair-covering-designs-with-at-least-as-ma/}{Bibliographic
  record and DOI}.
\end{enumerate}

\end{document}